\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!50!black,
 pdftitle={A Short Proof of the Exponential Integral Theorem},
 pdfauthor={Christopher D. Long and Antoine-Auguste Le Blanc}]{hyperref}
\newcommand{\A}{\overline{\mathbb Q}}
\newcommand{\C}{\mathbb C}
\newcommand{\B}{\mathcal B}
\newcommand{\dd}{\mathrm d}
\newtheorem{theorem}{Theorem}

\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .55em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .25em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip 0pt}{}{}
\renewcommand\section{\@startsection{section}{1}{0pt}{-1.6ex plus -.3ex minus -.2ex}{.6ex}{\normalfont\large\bfseries}}
\makeatother
\title{A Short Proof of the Exponential Integral Theorem}
\author{Christopher D. Long \qquad Antoine-Auguste Le Blanc\thanks{\raggedright Le Blanc cryptographic author identifier\newline \texttt{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}}}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For any nonconstant polynomial $q$ with algebraic coefficients and distinct
algebraic $A,B$, the integral $\int_A^B e^{q(x)}\,\dd x$ is transcendental.
We give a short proof of the more general criterion of EIT I and the linear
transfer theorem of EIT II. After division at an algebraic zero, regular
singularity forces the jumps of a Borel transform to be algebraic. A pole count
eliminates the jumps and residues separate the exponentials.
\end{abstract}

\section{Transfer and division}
Write $K=\A$. For each $j$, let $q_j,s_j\in K[x]$ with $n_j=\deg q_j\ge2$
and $\deg s_j\le n_j-2$. Let $\Gamma_j$ be a finite compact piecewise smooth chain
in $\C$ with boundary a degree-zero $K$-linear combination of algebraic points.
For finite families $a_j,b_\nu,\beta_\nu\in K$ with distinct $\beta_\nu$, set
\[
 F(z)=\sum_j a_j\int_{\Gamma_j}s_j(x)e^{zq_j(x)}\,\dd x,\qquad
 P(z)=\sum_\nu b_\nu e^{\beta_\nu z}.
\]
Either sum may be empty. Fix $\xi\in K^\times$.
\begin{theorem}[{\cite[Thm.~1.2]{II}}]\label{th}
$F(\xi)+P(\xi)=0$ if and only if $F\equiv0$ and all $b_\nu=0$.
\end{theorem}

\noindent\textit{Proof.} Suppose $U=F+P$ vanishes at $\xi$. To see that $U$ is an $E$-function, write
$q_j x^k=q_j'g+r$ with $\deg r<n_j-1$. Integration by parts replaces $q_j'g$
under the integral by $-g'/z$ plus endpoint terms. Since $\deg g'\le k$, the
moments with $0\le k\le n_j-2$ and endpoint exponentials form a differential
system over $K(z)$ \cite[Prop.~2.2]{I}. The coefficients of $z^m/m!$ are sums
of polynomial moments and powers. Evaluation of polynomial primitives at the
boundary bounds all conjugates by $C^{m+1}$ and gives a common denominator
through $m$ dividing $C^{m+1}\operatorname{lcm}(1,\ldots,C(m+1))$ for a fixed integer $C$.

By Beukers \cite[Prop.~4.1]{B}, $V=U/(z-\xi)$ is an $E$-function. Put
$\B(\sum v_m z^m/m!)=\sum v_m t^{-m-1}$, $H=\B V$ and $D=\dd/\dd t$.
Since $\B(zV)=-DH$, near infinity we have
\begin{equation}\label{c}
 -(D+\xi)H=\B U
 =\sum_j a_j\int_{\Gamma_j}\frac{s_j(x)\,\dd x}{t-q_j(x)}
    +\sum_\nu\frac{b_\nu}{t-\beta_\nu}.
\end{equation}
For $V=\sum v_m z^m/m!$, the series $\sum v_m w^m$ is a $G$-function by the
coefficient bounds and closure of polynomial recurrences under multiplication
by $m!$. By Andr\'e--Chudnovsky--Katz \cite[Thm.~6]{FR}, inversion $w=1/t$
and multiplication by $1/t$ give a Fuchsian annihilator $L\in\C(t)[D]$
of $H$ (take $L=1$ if $H=0$).

\section{The common tree}
Join a generic centre by segments to all distinct finite critical and boundary
values of the $q_j$. By \cite[Lemmas~7.1--7.2]{II}, each $\Gamma_j$ may be
replaced in the inverse image of this star $T$ by a chain with the same boundary.
This preserves $F$ by path independence, hence the germ in \eqref{c}.
For the polynomial moment method see \cite{PM}.

\newpage
\noindent On an oriented open edge $e$ write $x_{ji}$ for the inverse branches of $q_j$
and $c_{ji,e}$ for their signed chain coefficients. The integral sum in \eqref{c} becomes
\[
 \sum_e\int_e\frac{\psi_e(u)\,\dd u}{t-u},\qquad
 \psi_e=\sum_{j,i}a_jc_{ji,e}s_j(x_{ji})x_{ji}' .
\]
At a vertex $u_0$ a lift of degree $d$ contributes $O(|u-u_0|^{1/d-1})$, an integrable
bound. Thus $\B U$ is single-valued on the connected domain $\Omega=\C\setminus(T\cup\{\beta_\nu\})$.

\section{Single-valuedness and algebraic jumps}

Right division gives $L=Q(D+\xi)+r$ with $r\in\C(t)^\times$, since otherwise
$L$ would annihilate $e^{-\xi t}$, impossible by regular singularity at infinity.
By \eqref{c}, $H$ continues along every path in $\Omega$. Any loop changes it
by $ce^{-\xi t}$, also killed by $L$, so $c=0$. In fact $LH=0$ and \eqref{c} give
\begin{equation}\label{q}
 rH=Q(\B U).
\end{equation}
Take a small disk at a generic point of $e$ avoiding the $\beta_\nu$, poles of
$Q$ and zeros and poles of $r$. The lateral germs of $\B U$ extend across $e$
with difference $\lambda\psi_e$, $\lambda=\pm2\pi i$, by the Cauchy jump
formula \cite[\S7]{II}. By \eqref{q} the corresponding difference $h$ for $H$
satisfies $rh=\lambda Q(\psi_e)$ and $(D+\xi)h=-\lambda\psi_e$.

\section{Poles and residues}
On the smooth connected projective curve of $\C(t,(x_{ji})_{j,i})$ the function
$h$ is meromorphic since $D$ preserves this field. For polynomial primitives $S_j$ of $s_j$, set $A=\sum_{j,i}a_jc_{ji,e}S_j(x_{ji})$. Then
\[
 \dd h+\xi h\,\dd t=-\lambda\,\dd A .
\]
Over finite $t$ the $x_{ji}$ are integral, so $\dd A$ is regular and a pole of
$h$ is impossible since $\dd h$ would dominate $h\,\dd t$. At a pole of $t$ of
order $m$, each $x_{ji}$ has pole order $m/n_j$, so $\deg S_j<n_j$ gives
$\operatorname{ord}(\dd A)\ge-m$. If $k=\operatorname{ord}h\le0$, then
$\operatorname{ord}(h\,\dd t)=k-m-1<\min(k-1,-m)$, impossible. Thus $h$ is
holomorphic and vanishes above infinity, so $h=0$. Every $\psi_e$ vanishes and
$F(z)=\sum_e\int_e e^{zu}\psi_e(u)\,\dd u=0$. Now $\B U$ is rational, hence so is $H$
by \eqref{q}. Even for $\beta_\nu\in T$ we get
\[
 0=\operatorname{Res}_{t=\beta_\nu}\dd(e^{\xi t}H)=-e^{\xi\beta_\nu}b_\nu .
\]
This proves Theorem~\ref{th}, the converse being immediate.\hfill$\square$

\smallskip\noindent\textbf{EIT I \cite[Thm.~1.2]{I}.}
For nonconstant $q\in K[x]$ and $\partial\Gamma=\sum d_\alpha[\alpha]$ as above,
$I(z)=\int_\Gamma e^{zq(x)}\dd x$ has $I(\xi)\in K$ exactly when $I\equiv0$.
For $\deg q\ge2$ take $P=-I(\xi)$ if algebraic. For $q=ax+b$ use
$a\xi I(\xi)=\sum d_\alpha e^{\xi q(\alpha)}$. If $I(\xi)\in K$, Theorem~\ref{th} with $F=0$ gives $d_\alpha=0$ for $q(\alpha)\ne0$.
Thus $\sum d_\alpha=0$ forces $\partial\Gamma=0$, so $I\equiv0$. For a path from $A$ to $B\ne A$, $I(0)=B-A\ne0$.

\smallskip\noindent{\small\textit{AI assistance.} ChatGPT assisted with proof development, checks and writing.
Gemini suggested the monodromy and residue arguments.}
\end{document}